\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xurl}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\PrE}{\Pr}
\newcommand{\repo}{https://github.com/Aafimalek/novel-discoveries/tree/research/parallel-foundations/width-three-posets}
\title{Balanced pairs in two-arm poset branches:\ finite cutoffs and weighted rank pooling}
\author{Aafi Khan Malek\\[-2pt]
\small Independent researcher, Ahmedabad, India\\[-2pt]
\small \href{mailto:aafimalek2032@gmail.com}{aafimalek2032@gmail.com}}
\date{1 December 2026; revised 2 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We give two sufficient conditions for a balanced pair among marked points of
a finite partially ordered set. Both concern an incomparable pair $a,b$ and
the branch of points at or above $b$ and not above $a$. For a branch with arms of
lengths two and three, there is a balanced pair among $a$ and the branch if
$\Pr(a\prec b)\le7/30$, or if $\Pr(a\prec b)\le1/4$ and an extra comparison
holds. For two arms of arbitrary finite lengths below a common chain prefix
of length $h\ge2$, suppose $\Pr(a\prec b)\le1/2$ and cross comparisons hold
at offsets $d,e$ with $de\le(h-1)(d+e)$. Then $a\prec z$ is balanced for
some $z$ in the branch. The common ingredient is monotonicity of
linear-extension cutoff counts for each fixed branch order. In the first
case we use exact finite inequalities and exhibit a sharp obstruction
for the counting relaxation. In the second we transfer weighted rank
inequalities to extension counts. Lean~4 checks both conditions; the formal
statement of the first places the balanced pair only somewhere in the poset,
not among the marked points. Neither result solves the full width-three case of the
$1/3$--$2/3$ conjecture.
\end{abstract}


\section{The two-by-three branch}
For a finite poset $P$, let $e(P)$ be its number of linear extensions.
Write $u\prec_L v$ when $u$ precedes $v$ in an extension $L$, and write
$\PrE(u\prec v)$ for the probability under the uniform choice of $L$.
A pair of distinct elements is balanced if that probability belongs to
$[1/3,2/3]$. The $1/3$--$2/3$ conjecture asks for a balanced pair in every
finite non-chain. Brightwell, Felsner and Trotter established a general
bound below $1/3$ \cite{bft}; a recent preprint by Aires, Chan, Pak and
Panova improves that bound by a positive amount \cite{acpp}.
Linial's width-two case and Sah's quantitative strengthening concern
the best comparison anywhere in the poset \cite{linial,sah}.
Theorems~\ref{thm:main} and~\ref{thm:weighted} locate a balanced
comparison in a specified subset of an otherwise unrestricted ambient poset. Section~\ref{sec:weighted} treats
arbitrary arm lengths under different local order assumptions. It does not
subsume the finite theorem below: its common prefix must have length at
least two.

\begin{theorem}\label{thm:main}
Let $a,b,x,X,y,Y,Z$ be distinct elements of $P$, and suppose that
$b\not\le_P a$ and every strict predecessor of $a$ is a strict
predecessor of $b$. Suppose further that
\[
S=\{z\in P:b\le_P z,\ a\not<_P z\}
  =\{b,x,X,y,Y,Z\},\qquad
b<_P x<_P X,\quad b<_P y<_P Y<_P Z.
\]
Set $p=\PrE(a\prec b)$. There is a balanced pair among these seven
elements if $p\le7/30$, or if $x<_P Z$ and $p\le1/4$.
Other cross-arm comparisons are allowed.
\end{theorem}

\section{From extensions to cutoff mixtures}
There are ten ways to interleave $(x,X)$ and $(y,Y,Z)$ after $b$.
Use $\sigma$ for such an induced order of $S$ and, for $0\le j\le6$,
let $q_{\sigma,j}$ count extensions with induced order $\sigma$ in
which exactly $j$ members of $S$ precede $a$.

\begin{lemma}\label{lem:monotone}
For every $\sigma$, $q_{\sigma,j+1}\le q_{\sigma,j}$ for $0\le j<6$.
\end{lemma}
\begin{proof}
For an extension counted at $j+1$, exchange $a$ with the last preceding
member $u$ of $S$. Moving $a$ earlier is legal: each of its strict
predecessors precedes $b$ in the poset and thus precedes $u$.
Moving $u$ later is legal as well. If a strict successor $z$ of $u$
occurred between $u$ and $a$, then $b\le_P z$. Moreover $a\not<_P z$,
since $z$ preceded $a$ in the extension. Thus $z\in S$, contrary to
the choice of $u$. The exchange preserves $\sigma$ and decreases the
cut by one. The first member of $S$ after $a$ in the resulting extension
is $u$, so the exchange can be reversed. This gives the injection.
\end{proof}

Write $q_{\sigma,7}=0$ and $w_{\sigma,k}=q_{\sigma,k}-q_{\sigma,k+1}$
for $0\le k\le6$. Thus the histogram is a nonnegative integer mixture
of 70 components. Component $(\sigma,k)$ consists of one occurrence
of each cut $j=0,\dots,k$ and has mass $k+1$.
Let $C_{\sigma,k}(u,v)$ count its cuts with $u\prec v$. For $u,v\in S$
this is either $0$ or $k+1$, according to $\sigma$. For $v\in S$ of
zero-based rank $r_\sigma(v)$,
\[
 C_{\sigma,k}(a,v)=\min\{k+1,r_\sigma(v)+1\},
 \qquad C_{\sigma,k}(v,a)=k+1-C_{\sigma,k}(a,v).
\]
The extension count for a comparison is therefore
$C(u,v)=\sum_{\sigma,k}w_{\sigma,k}C_{\sigma,k}(u,v)$ and the total
mass is $N=\sum_{\sigma,k}w_{\sigma,k}(k+1)=e(P)$.
If $x<_P Z$, all weights on orders with $Z$ before $x$ vanish.

\section{Eliminating strict-majority orders}
Assume no pair among the seven is balanced. Direct each pair in the
direction whose extension fraction is strictly greater than $2/3$.
A directed triangle is impossible: by the union bound, its three
events would have a common extension, whereas no linear order can
realize a directed cycle. A tournament with no directed triangle is
transitive, since $u$ before $v$ and $v$ before $w$ force $u$ before
$w$. The resulting total order begins with $b$: it precedes the five
arm elements in every extension, and $\PrE(b\prec a)=1-p>2/3$
under either hypothesis. There are 60 possible such orders, obtained
from the ten interleavings and the six placements of $a$ after $b$.

For a nonnegative list of comparison coefficients $c=(c_{uv})$,
let $\Phi_c(C)=\sum c_{uv}C(u,v)$, $B=c_{ba}$, and
$T=\sum_{uv\ne ba}c_{uv}$. Table~\ref{tab:cert} lists 25 coefficient
vectors. The exact checks in the supplement show:
\begin{enumerate}
\item For each listed row and each of the 70 components,
\[
 30\Phi_c(C_{\sigma,k})\le (23B+20T)(k+1),\qquad T>0.
\]
\item Every possible majority order directs all the comparisons with
positive coefficient in at least one row forward. If $a$ is not
immediately after $b$, one may choose a row with $B=0$.
\end{enumerate}
For the $7/30$ bound, sum the first inequality over the mixture and
choose a row as in item 2. Its $ba$ term contributes at least
$23BN/30$ and its other terms strictly more than $20TN/30$.
This contradicts the summed inequality.

For the restricted $1/4$ bound, the same rows with $B=0$ dispose
of the 50 later placements. With $a$ immediately after $b$, use
one of the following coefficient vectors, according to which arm
begins first in the majority order:
\[
 c_X=12\,ba+6\,ax+2\,xy+xY,\qquad
 c_Y=12\,ba+6\,ay+2\,yx+yX.
\]
Here a symbol such as $xy$ denotes the comparison $x\prec y$.
Each active component satisfies $\Phi_c\le15(k+1)$; for $c_X$ the
check uses only orders with $x$ before $Z$, and for $c_Y$ it uses
all orders. In either case $C(b,a)\ge 3N/4$ and the other three
comparisons are strong. Hence $\Phi_c>12(3N/4)+9(2N/3)=15N$,
a contradiction. This proves Theorem~\ref{thm:main}.

\section{An explicit width-three family}
Let $m\ge 6$. Start with $a$ isolated and with the two arms
$b<x<X$ and $b<y<Y<Z$. Put two chains $U=(u_1,\ldots,u_m)$
and $V=(v_1,\ldots,v_{m+1})$ above all of $a,X,Y$; impose only
the transitive consequences of these relations. The elements of
$U$ and $V$ are incomparable with $Z$. We have three covering chains
$(b,x,X,U)$, $(y,Y,Z)$ and $(a,V)$ and the three-element antichain
$\{a,x,y\}$, so the width is exactly three. The exclusive upset of
$b$ relative to $a$ is the specified branch, and the predecessor
hypothesis holds because $a$ is minimal.

\begin{proposition}
Set $k=2m+1$ and $C=\binom{k}{m}$. There are $(36k+70)C$ linear
extensions of this poset, of which $(6k+10)C$ have $a$ before $b$
and $(18k+28)C$ have $x$ before $y$.
\end{proposition}
\begin{proof}
Let $D=\{b,x,X,y,Y\}$. The six possible orders of $D$ arise from
shuffling the two arms of length two after $b$. Cut each extension
just after the completion of $D\cup\{a\}$; the two exterior chains
have not yet started. If $Z$ is still absent, insert $a$ in any of
six slots in an order of $D$. This yields 36 prefixes, of which six
have $a$ before $b$ and 18 have $x$ before $y$. Each has $(k+1)C$
completions: independently shuffle the exterior chains and place $Z$
in one of $k+1$ slots.

If $Z$ is present in the prefix, first suppose it precedes the last
element of $D$. Across the six orders of $D$ it can be placed in
four slots after $Y$ but before the last element: one in $bx yY X$,
one in $by xY X$, and two in $byY xX$. Only the first of these
orders has $x$ before $y$. For each resulting
word insert $a$ into any of seven slots, exactly one of which is
before $b$. This gives 28 prefixes, of which four have $a$ before
$b$ and seven have $x$ before $y$. Otherwise $Z$ follows all of $D$
and precedes $a$ (which must finish the prefix). This gives six
additional prefixes, of which none has $a$ before $b$ and three
have $x$ before $y$. Each prefix containing $Z$ has $C$ completions.
Adding the contributions proves all three counts.
\end{proof}

Thus $\PrE(a\prec b)=(6k+10)/(36k+70)<1/6$, so
Theorem~\ref{thm:main} gives a balanced comparison within the branch
and $a$. The exact counts also identify $x,y$ as one such pair.
The ambient posets have disjoint three-element antichains
$\{a,x,y\}$ and $\{Z,u_1,v_1\}$, and $Z$ has at least $2m+1$
incomparable partners. The cover graph contains the cycle
$b,x,X,u_1,Y,y,b$. Thus neither Fathi's no-disjoint-antichains
hypothesis nor the width-three incomparability bound stated in
that preprint \cite{fathi} applies to this family. This is a
comparison of hypotheses, not a claim that the family lacks other
balanced comparisons. A separate exact counting program audits
the displayed formulas on finite instances.

\section{A sharp obstruction in the counting model}
The relaxation alone cannot raise $7/30$ even to $1/4$ without
the extra relation. In the order $bxXyYZ$ put weight $5s$ on each
cut $0$ through $3$, and additional weight $t$ on cuts $0,1$.
In the order $byYZxX$ put weight $2s$ on each cut $0$ through $4$.
For $0<t<9s$ the majority order is $baxXyYZ$, with every forward
comparison strictly above $2/3$; the total mass is $30s+2t$ and
$p=(7s+t)/(30s+2t)$. With $s=2,t=1$ this gives $15/62$ and
no balanced comparison. The probabilities can approach $7/30$
from above. For each forward pair the excess of three times its count
over twice the mass is linear in $s,t$. The audit checks it is
nonnegative at $t=0$ and $t=9s$, with at least one strict endpoint;
this proves strict positivity throughout the indicated open interval.
These are histograms, not a construction of a poset.

\section{Asymmetric diagonal gates}\label{sec:weighted}
We now use the same fixed-order cutoff principle for branches with no
bound on their arm lengths. The conclusion in this setting is a balanced
comparison with the distinguished element $a$.

\subsection{Statement}
Let \(a,b\) be
incomparable in a finite poset. Every strict predecessor of \(a\)
is strictly below \(b\). Assume that the probability \(\PrE(a\prec b)\)
is at most \(1/2\). The exclusive branch
\[
 S=\{z:\ b\le z,\ a\not\le z\}
\]
consists of a common \(b\)-first chain prefix of length \(h\ge2\),
below two internally ordered arms \(X=(x_0,\ldots)\) and
\(Y=(y_0,\ldots)\). The two rails partition the remaining branch
points; either may be empty. For nonnegative integers \(d,e\),
assume \(x_i<y_{i+d}\) and \(y_j<x_{j+e}\) whenever the indicated
endpoints exist. Additional cross relations are allowed.

\begin{theorem}\label{thm:weighted}
If \(de\le(h-1)(d+e)\), some \(z\in S\) makes the comparison
\(a\prec z\) balanced. This suffices for arbitrary finite rail lengths.
\end{theorem}
The \href{https://github.com/Aafimalek/novel-discoveries/tree/b6e15ab63380419495d7fe9813427c704283e869/width-three-posets/verification/diagonal-gated-two-arm-branches/lean-asymmetric-weighted-class}{Lean endpoint}
is \texttt{WidthThree.Diagonal.Labels.balanced\_of\_diagonal\_product}.
The independent typed audit states
\(N\le3C(a<z)\le2N\) for ranking count \(N\).
The strict replay on Lean 4.36.0 uses only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The exact gate and good-pair hypotheses are essential to the stated
scope; general width three is not claimed.

\subsection{Weighted count transfer}
Fix one induced branch order and let \(c_k\) count ambient rankings
with exactly \(k\) branch points before \(a\) in that order. As in the finite case, we retain the ambient extension counts for each order rather than averaging induced orders uniformly.
The \href{https://github.com/Aafimalek/novel-discoveries/commit/2c65834be82b6d2f1dc072a26c8f4c7994bcb946}{fixed-order swap lemma}
makes \(c_k\) nonincreasing. Append zero beyond the last cut
and put \(w_t=c_{t-1}-c_t\ge0\). For a branch point of one-based
rank \(r\), the count for \(a\) before that point in the fixed order is
\[
 F(r)=\sum_{k<r}c_k=\sum_{t\ge1}w_t\min(r,t).
\]
Suppose every induced order satisfies
\(p r_x+q r_y\le(p+q)(r_u+r_v)\), for fixed nonnegative
integer weights \(p,q\). For each threshold \(t\),
\[
 p\min(r_x,t)+q\min(r_y,t)
 \le(p+q)\min(r_u+r_v,t)
 \le(p+q)(\min(r_u,t)+\min(r_v,t)).
\]
The first inequality follows by bounding the left side both by
\(p r_x+q r_y\) and by \((p+q)t\). Summing with coefficients \(w_t\)
and then across induced orders gives the corresponding ambient count
inequality. This does not require independent cuts or equal weighting
of distinct induced orders.

\subsection{Proof of Theorem~\ref{thm:weighted}}
Write the prefix as \(b=s_0<s_1<\dots<s_{h-1}\).
Every prefix point lies below every rail point, so \(s_k\) has one-based
rank \(k+1\) in every induced order of \(S\). Since \(x_0<\dots<x_{i-1}\)
lie below \(x_i\), a rail point \(x_i\) has rank at least \(h+i+1\);
similarly for \(y_j\). The case \(p=1\), \(q=0\) of the transfer above
gives the pooling rule: if \(r_z\le r_u+r_v\) in every induced order, then
\(C(a,z)\le C(a,u)+C(a,v)\), where \(C(a,z)\) counts extensions with
\(a\prec z\).

Assume that no comparison \(a\prec z\) with \(z\in S\) is balanced, and
let \(N=e(P)\). Call \(z\) low if \(3C(a,z)<N\) and high if
\(3C(a,z)>2N\); every \(z\in S\) is one or the other. By the pooling rule,
if \(u,v\) are low and \(r_z\le r_u+r_v\) in every induced order, then
\(C(a,z)<2N/3\), so \(z\) is low.

\emph{Prefix.} Since \(\PrE(a\prec b)\le1/2\), the point \(b\) is low.
If \(s_{k-1}\) is low, then \(r_{s_k}=k+1\le2k=2r_{s_{k-1}}\), so
\(s_k\) is low by pooling with \(u=v=s_{k-1}\). Hence the whole prefix
is low.

\emph{Anchor choice.} Let \(0\le i\le|X|\) and \(0\le j\le|Y|\), and
suppose that \(x_0,\dots,x_{i-1}\) and \(y_0,\dots,y_{j-1}\) are low. Put
\(u_X=x_{i-1}\) if \(i>0\) and \(u_X=s_{h-1}\) if \(i=0\); define \(u_Y\) from
\(y_{j-1}\) in the same way. Both points are low, and in every induced
order \(r_{u_X}\ge h+i\) and \(r_{u_Y}\ge h+j\). The later of the two has
the whole prefix, \(x_0,\dots,x_{i-1}\) and \(y_0,\dots,y_{j-1}\) at or
before it, so its rank is at least \(h+i+j\). Put
\(M=\max\{\min(i,j),|i-j|\}\). If \(|i-j|\le\min(i,j)\), take
\(u=u_X\), \(v=u_Y\); adding the bound \(h+i+j\) for the later one to
the bound \(h+\min(i,j)\) for the earlier one gives
\(r_u+r_v\ge 2h+i+j+\min(i,j)\). If \(|i-j|>\min(i,j)\), take \(u=v\)
to be the anchor of the longer low prefix, that is, \(u_X\) if \(i>j\)
and \(u_Y\) if \(j>i\); then \(r_u+r_v\ge2(h+\max(i,j))=2h+i+j+|i-j|\).
In both cases,
\begin{equation}\label{eq:anchors}
 r_u+r_v\ge 2h+i+j+M\quad\text{in every induced order.}
\end{equation}
In the second case, two distinct low points may not suffice. For example,
take \(h=2\), \(d=0\), \(e=3\), \(i=3\), \(j=0\), and an induced order
beginning \(b,s_1,x_0,x_1,x_2,y_0,x_3\). The low points
\(b,s_1,x_0,x_1,x_2\) have ranks \(1,\dots,5\). Any two distinct ones
have rank sum at most \(9<10=2h+i+j+M\), whereas \(u=v=x_2\) gives \(10\).

\emph{All points low.} If every point of \(S\) is low, take \(i=|X|\),
\(j=|Y|\) and the low points \(u_X,u_Y\). Every \(z\in S\) satisfies
\(z\le u_X\) or \(z\le u_Y\). Thus every extension has \(a\prec u_X\),
\(a\prec u_Y\), or all of \(S\) before \(a\). Summing the swap-lemma
monotonicity over induced orders, at most as many extensions have all of
\(S\) before \(a\) as have no point of \(S\) before \(a\), and each of the
latter has \(a\prec b\). Hence
\(N\le C(a,u_X)+C(a,u_Y)+C(a,b)<N\), a contradiction.

\emph{High points in one rail.} Suppose that \(X\) has a high point and
every point of \(Y\) is low. Let \(x_i\) be the first high point of \(X\),
and choose \(u,v\) as above with this \(i\) and \(j=|Y|\). At most
\(h+i+|Y|\) points of \(S\) precede \(x_i\), so
\(r_{x_i}\le h+i+|Y|+1\le r_u+r_v\) by \eqref{eq:anchors} and \(h\ge1\).
Pooling makes \(x_i\) low, a contradiction. The case with the roles of
\(X\) and \(Y\) exchanged is symmetric.

\emph{High points in both rails.} Let \(x_i,y_j\) be the first high
points of the two rails. Put
\[
 B=h+i+j+1,\quad \delta=i-j,\quad
 M=\max\{\min(i,j),|\delta|\}.
\]
The anchors chosen above satisfy \(r_u+r_v\ge B+(h-1)+M\) in every
induced order, by~\eqref{eq:anchors}.
The earlier head has rank at most \(B\). If \(x_i\) is later its
rank is at most \(B+d+\delta\); if \(y_j\) is later the bound is
\(B+e-\delta\). These gate bounds remain valid at finite ends:
if a gate endpoint is absent the opposing rail ends before that
index. Weight the first high ranks by \(e,d\), respectively. Their
weighted excess over \((d+e)B\) is at most
\(de+e\delta\) or \(de-d\delta\), in either case at most
\((d+e)((h-1)+M)\). Weighted pooling therefore contradicts
the two high comparisons and the two low anchor comparisons
when \(d+e>0\). If both offsets vanish and there are two heads,
the gates at index zero would force opposite strict orders.
This proves Theorem~\ref{thm:weighted}.

In the
\href{https://github.com/Aafimalek/novel-discoveries/tree/b6e15ab63380419495d7fe9813427c704283e869/width-three-posets/verification/diagonal-gated-two-arm-branches/lean-asymmetric-weighted-class}{Lean development},
the prefix, all-low and one-rail cases are assembled in
\texttt{Labels.\allowbreak balanced\_of\_\allowbreak firstHigh\_\allowbreak obstruction}, and the two-rail case
is \texttt{Labels.\allowbreak heads\_not\_\allowbreak both\_high\_\allowbreak product}. The
\href{https://github.com/Aafimalek/novel-discoveries/tree/1ec4dfe997e57556815c849c30fb2cc4c384428e/width-three-posets/verification/diagonal-gated-two-arm-branches/lean-all-fixed-anchors}{anchor
choice} and~\eqref{eq:anchors} are \texttt{Labels.\allowbreak exists\_fixed\_\allowbreak anchors}.

The same assembly, with unweighted pooling in the two-rail case, was
checked earlier in Lean under the condition \(\max(d,e)\le2h-2\)
(\href{https://github.com/Aafimalek/novel-discoveries/tree/5b1476e2b00d787dc6ae630fefd4b8510d0e50e3/width-three-posets/verification/diagonal-gated-two-arm-branches/lean-complete-rank-only-class}{\texttt{Labels.\allowbreak balanced\_of\_\allowbreak diagonal\_gates}}).
That condition implies the product criterion, because
\(de\le(h-1)(d+e)\) is equivalent to \((d-h+1)(e-h+1)\le(h-1)^2\).
The converse fails. When \(h=4\), offsets \((4,12)\) satisfy the product
criterion but not \(\max(d,e)\le2h-2\). More generally, if one
offset is at most \(h-1\), the criterion does not put an upper bound on
the other. This compares two sufficient conditions, not the scope of
the other results on balanced pairs cited above.

\section{Reproducibility}
The \href{\repo/verification/two-by-three-balanced}{Lean package}
proves \texttt{WidthThree.balanced\_of\_twoByThreeShape}. Its hypotheses
are those of Theorem~\ref{thm:main} for an injective labelling
\(v\colon\{0,\dots,6\}\to P\) with \((v_0,\dots,v_6)=(b,x,X,y,Y,Z,a)\).
Probabilities are written as integer inequalities between counts of
rankings, the injective strictly monotone maps from \(P\) to
\(\{0,\dots,n-1\}\); for \(n=|P|\) these are the linear extensions.
Let \(N\) be the number of rankings and \(C(u,w)\) the number with \(u\)
ranked before \(w\). The formal conclusion is that some distinct
\(u,w\in P\) satisfy \(N\le3C(u,w)\le2N\). This is weaker than
Theorem~\ref{thm:main}: the formal statement places the balanced pair
only somewhere in \(P\), not among the seven marked elements. The Lean
proof does take the two witnesses from among the \(v_k\), but the
statement does not record this, so the location in
Theorem~\ref{thm:main} rests on the written proof above. The package checks
the actual extension counts, their antitone histogram, the exact
cutoff decomposition, the strict-majority order classification,
and the finite inequalities. The replay used Lean 4.36.0 and the
pinned Mathlib in the package. The theorem audit lists only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
An independent short Python audit accompanies the finite result. The weighted result has its own linked typed audit and strict replay. The original notes remain available in the repository.
This work does not settle the full width-three or unrestricted conjecture.

\paragraph{Research and verification.}
This paper is AI-authored. AI systems (ChatGPT and OpenAI Codex)
produced the arguments, the Lean checks and the text. Codex was not used
in the two-by-three result. ChatGPT combined the two original notes into
this manuscript. Aafi Khan Malek directed the project and checked the
results. Claude (Anthropic) made the 2 December revisions.

\section*{Statements and Declarations}
\paragraph{Funding and competing interests.}
No funding was received for this work. The author declares no competing
interests.
\paragraph{Data and code availability.}
The \href{\repo/paper}{editable manuscript and independent audit scripts}
and the \href{\repo/verification/two-by-three-balanced}{Lean sources and
replay instructions} are publicly available. No external datasets were used.

\begin{table}[htbp]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{r l r @{\hspace{1em}} r l r}
\toprule
Row & Coefficients & $23B+20T$ & Row & Coefficients & $23B+20T$\\ \midrule
1 & $2\,\mathit{Xa}+3\,\mathit{Za}$ & 100 & 14 & $2\,\mathit{Ya}+\,\mathit{xa}$ & 60\\
2 & $\,\mathit{Xa}+\,\mathit{Ya}$ & 40 & 15 & $2\,\mathit{aX}+6\,\mathit{ay}+15\,\mathit{xa}$ & 460\\
3 & $30\,\mathit{ax}+60\,\mathit{ba}+5\,\mathit{xY}+3\,\mathit{xZ}+10\,\mathit{xy}$ & 2340 & 16 & $\,\mathit{Xa}$ & 20\\
4 & $4\,\mathit{ay}+6\,\mathit{xa}+\,\mathit{yX}$ & 220 & 17 & $2\,\mathit{Xa}+\,\mathit{ya}$ & 60\\
5 & $\,\mathit{xy}+7\,\mathit{ya}$ & 160 & 18 & $7\,\mathit{Xa}+\,\mathit{yX}$ & 160\\
6 & $2\,\mathit{ay}+4\,\mathit{ba}+\,\mathit{yx}$ & 152 & 19 & $7\,\mathit{Za}+\,\mathit{xy}$ & 160\\
7 & $20\,\mathit{ax}+5\,\mathit{xY}+3\,\mathit{xZ}+30\,\mathit{ya}$ & 1160 & 20 & $7\,\mathit{Xa}+\,\mathit{yx}$ & 160\\
8 & $7\,\mathit{xa}+\,\mathit{yx}$ & 160 & 21 & $7\,\mathit{Za}+\,\mathit{xY}$ & 160\\
9 & $6\,\mathit{ay}+12\,\mathit{ba}+\,\mathit{yX}+2\,\mathit{yx}$ & 456 & 22 & $3\,\mathit{YX}+5\,\mathit{Yx}+20\,\mathit{aY}+30\,\mathit{ya}$ & 1160\\
10 & $\,\mathit{Ya}$ & 20 & 23 & $7\,\mathit{Za}+\,\mathit{xZ}$ & 160\\
11 & $7\,\mathit{Ya}+\,\mathit{xy}$ & 160 & 24 & $\,\mathit{Za}$ & 20\\
12 & $7\,\mathit{Ya}+\,\mathit{xY}$ & 160 & 25 & $3\,\mathit{Za}+\,\mathit{xa}$ & 80\\
13 & $4\,\mathit{Yx}+10\,\mathit{aY}+15\,\mathit{ya}$ & 580 &  &  & \\
\bottomrule
\end{tabular}
\caption{Integer certificate rows. The independent audit enumerates the 70 components and 60 orders, checks all row inequalities and budgets, and checks coverage.}
\label{tab:cert}
\end{table}

\end{document}